\documentclass[11pt]{article}
\usepackage[margin=1.15in]{geometry}
\usepackage{amsmath,amsthm,amssymb}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\ind}{\mathbf{1}}
\newcommand{\F}{\mathcal F}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\ii}{\mathrm i}

\title{Poisson returns of the random walk barycentre\\
in the symmetric Cauchy domain of attraction}
\author{Yiheng Fang\thanks{New York University. ORCID: 0009-0002-0607-1355.}}
\date{}

\begin{document}
\maketitle

\begin{abstract}
Let $G_n$ be the arithmetic mean of the first $n$ positions of a
one-dimensional random walk with symmetric increments. Suppose that
the position at time $n$, divided by $a_n$, converges in law to a
standard Cauchy variable. We prove that the barycentre visits every
nonempty open interval infinitely often almost surely if
$H_N=\sum_{n\le N}a_n^{-1}$ diverges, and escapes in absolute value
otherwise. In the recurrent case, for each fixed target $x$, the points
$(H_n/H_N,H_N(G_n-x))$ converge in law to a Poisson random measure
of intensity $2/\pi$ per unit area. For standard Cauchy increments,
the minimum distance to $x$ between times $N^\varepsilon$ and $N$,
multiplied by $\log N$, has a limiting exponential distribution of
rate $4(1-\varepsilon)/\pi$ for $0<\varepsilon<1$. A local limit
theorem describes the position of the walk when its barycentre
returns to a shrinking interval. We use this position to exclude
closely spaced returns at an arbitrarily small cost in expected
count. The argument covers both lattice and nonlattice increments.
\end{abstract}



\section*{Acknowledgments}

\newpage
\section{Introduction}

How often does the running average of a random walk approach a given
point? At stable index one, even the question of recurrence depends on
the slowly varying factor in the scale of the walk. We identify the
criterion and, in the recurrent case, describe the times and locations
of visits to shrinking intervals.

Let $X_1,X_2,\ldots$ be independent identically distributed real
variables with $X_1\stackrel{\mathrm d}= -X_1$. Put $S_0=G_0=H_0=0$ and
\[
 S_n=\sum_{j=1}^n X_j,\qquad G_n=\frac1n\sum_{j=1}^n S_j,\qquad
 H_n=\sum_{j=1}^n\frac1{a_j}.
\]
Throughout, the deterministic numbers $a_n>0$ satisfy
\begin{equation}\label{domain}
 S_n/a_n\Rightarrow Z,\qquad
 \Prob(Z\in\dd z)=\frac{\dd z}{\pi(1+z^2)},\qquad
 \E e^{\ii uZ}=e^{-|u|}.
\end{equation}
Write $H_\infty=\lim_n H_n$. On locally finite point measures on
$E=(0,1]\times\R$ we use the vague topology generated by
$\mu\mapsto\mu(f)=\int f\dd\mu$ for $f\in C_c(E)$.

\begin{theorem}\label{poisson}
If $H_\infty=\infty$, then for every fixed $x\in\R$,
\[
 \Xi_N=\sum_{n=1}^N\delta_{(H_n/H_N,\,H_N(G_n-x))}
 \ \Rightarrow\ \operatorname{PRM}(c_0\dd t\dd y),\qquad c_0=2/\pi .
\]
Here $\delta_p$ is unit mass at $p$. The limiting random measure has
independent Poisson counts on disjoint Borel sets of finite area,
with means equal to $c_0$ times their areas.
\end{theorem}

\begin{corollary}\label{minimum}
For standard Cauchy increments, fixed $x\in\R$ and $0<\varepsilon<1$,
\[
 (\log N)\min_{\lceil N^\varepsilon\rceil\le n\le N}|G_n-x|
 \ \Rightarrow\ \operatorname{Exp}\!\left(\frac{4(1-\varepsilon)}{\pi}\right),
\]
where $\operatorname{Exp}(q)$ has survival function $e^{-qz}$ for $z\ge0$.
\end{corollary}

\begin{theorem}\label{rec}
If $H_\infty=\infty$, then almost surely $G_n$ visits every nonempty
open interval infinitely often. If $H_\infty<\infty$, then
$|G_n|\to\infty$ almost surely.
\end{theorem}

Grill \cite{Grill} obtained a lower envelope test for the average of
a simple random walk. Lo and Wade \cite[Theorems~1.5 and~1.6]{LoWade}
proved recurrence in dimension one for nondegenerate symmetric
integrable increments and for centred increments of positive finite
variance. They proved transience for symmetric lattice increments in
the domain of normal attraction of a symmetric stable law of index
below one. Theorem~\ref{rec} answers their question about a recurrence
criterion in the symmetric index-one case. Hu, Wang and Dong
\cite{HuWangDong} obtained an iterated logarithm law for the centre of
mass under strong approximation.

For $S_n$ itself, a sum of reciprocal normings also appears in the
index-one hitting-time law of P\`ene, Saussol and Zweim\"uller
\cite{PeneEtAl}. For $G_n$ the key observation is that a return
constrains $n(G_n-x)$ to a window of width $O(n/H_N)$, yet the next
step of this sum is $S_{n+1}-x$, typically of order $a_n$.
Section~2 shows that $n/H_N=o(a_n)$ away from time zero on the
$H$-clock. Section~3 quantifies the size of $S_n$ at a return.
Section~4 uses this mark to exclude short gaps between retained visits.
In Section~5 we factor the expectations of products of retained weights
at large time ratios and recover the full Laplace functional.

\section{Normings and the return clock}

Write $\phi(u)=\E e^{\ii uX_1}$, real by symmetry. For an independent
copy $X'_1$, put $D=X_1-X'_1$ and
$F(u)=1-|\phi(u)|^2=\E[1-\cos(uD)]$.

\begin{lemma}\label{scale}
We have $a_n\to\infty$ and, locally uniformly in $u$,
\begin{equation}\label{phi}
 n(1-\phi(u/a_n))\longrightarrow |u|.
\end{equation}
Moreover, $a_n=O(n^2)$ and $a_m/a_n\to c$ whenever $m/n\to c\in[0,\infty)$
with $m\ge1$ and $n\to\infty$.
\end{lemma}

\begin{proof}
Nondegeneracy gives $0<d_1<d_2<\infty$ with
$\Prob(d_1\le|D|\le d_2)>0$.
Thus $F(u)>0$ for small nonzero $u$. A bounded subsequence of $a_n$
would give tightness of the corresponding $S_n$ by \eqref{domain},
hence equicontinuity of their characteristic functions at zero.
This contradicts $\phi(u)^n\to0$ for each such $u$. Thus $a_n\to\infty$.
By tightness, the characteristic functions of $S_n/a_n$ converge
uniformly on compacts to $e^{-|u|}$. There $\phi(u/a_n)>0$ eventually,
so taking logarithms gives \eqref{phi}.

If $m/n\to c>0$, then \eqref{phi} gives $S_m/a_n\Rightarrow cZ$.
Comparison with $S_m/a_m\Rightarrow Z$ forces $a_m/a_n\to c$.
Indeed a subsequential limit zero gives degeneracy, infinity violates
tightness, and the Cauchy scale identifies any finite positive limit.
By compactness, $a_m/a_n=m/n+o(1)$ uniformly for $m/n$ in compact
subintervals of $(0,\infty)$. In particular, eventually
\begin{equation}\label{half}
 1/3\le a_{\lfloor n/2\rfloor}/a_n\le2/3.
\end{equation}
Iteration down to a fixed finite range gives $a_n=O(n^{\log_2 3})$.
If $m/n\to0$ and $m\to\infty$, halve $n$ with integer parts until
the index $j$ satisfies $m\le j<2m$. The number of steps diverges,
so $a_j/a_n\to0$ by \eqref{half} and $a_m/a_j$ stays bounded.
For bounded $m$ use $a_n\to\infty$. These cases suffice by subsequences.
\end{proof}

When $H_\infty=\infty$, fix $0<\tau<1$ and put
\[
 t_n=H_n/H_N,\qquad \lambda_n=t_n-t_{n-1}=1/(a_nH_N),\qquad
 I_N=\{1\le n\le N:t_n\ge\tau\}.
\]
\begin{lemma}\label{clock}
The mesh $\max_{n\le N}\lambda_n$ tends to zero, $\min I_N\to\infty$
and, uniformly on $I_N$,
\begin{equation}\label{scales}
 H_N/n\to0,\qquad n/(a_nH_N)\to0.
\end{equation}
There exist $K_N\to\infty$ such that
\begin{equation}\label{gap}
 e_N:=\sup_{n\in I_N}\sum_{n<m\le\min(K_Nn,N)}\lambda_m\to0 .
\end{equation}
\end{lemma}
\begin{proof}
The first two assertions follow from $\inf_n a_n>0$ and $H_N\to\infty$.
For fixed $B>1$, Lemma~\ref{scale} gives the Riemann sums
\[
 \frac{a_n}n\sum_{n/B\le j\le n}a_j^{-1}\to\log B,\qquad
 \frac{a_n}n\sum_{n<j\le Bn}a_j^{-1}\to\log B .
\]
Letting $B$ grow in the first limit yields $n/a_n=o(H_n)$.
Also $H_n/n\to0$ by Ces\`aro averaging. Now $H_n\le H_N\le H_n/\tau$
on $I_N$, proving \eqref{scales}. The second limit gives \eqref{gap}
for every fixed multiplier $B$. For integers $j\ge2$ choose increasing
thresholds $N_j$ beyond which the supremum for $B=j$ is at most $1/j$.
Set $K_N=j$ on $[N_j,N_{j+1})$.
\end{proof}

\section{A local limit with the walk position as a mark}

The following estimate is independent of clock divergence. The mark
records the endpoint $S_n/a_n$ at a visit of $G_n$.

\begin{proposition}\label{local}
Let $n\to\infty$ and $b=b_n>0$ satisfy $b/a_n\to0$ and $1/b=o(n)$.
For each $R>0$, eventually
\begin{equation}\label{conc}
 \sup_{z\in\R}\Prob(|G_n-a_nz|\le Rb)\le C_R b/a_n .
\end{equation}
There is a measure $\nu$ of mass $c_0$ with bounded continuous density
such that for $z=z_n\to0$ and nonnegative $w\in C_c(\R)$,
\begin{equation}\label{mark}
 \frac{a_n}b\E\!\left[w\!\left(\frac{G_n-a_nz}b\right)
 \ind_{\{S_n/a_n\in\,\cdot\,\}}\right]
 \ \Rightarrow\ \left(\int_{\R}w(y)\dd y\right)\nu .
\end{equation}
Convergence is weak, including total masses, and holds also for tests
$w_n\to w$ uniformly with common compact support.
\end{proposition}

Reversing the increments and applying \eqref{phi} to the logarithm
of the product gives, by Riemann summation,
\begin{align*}
 \Psi_n(u,v)&:=\E\exp\!\left(\ii\frac{uG_n+vS_n}{a_n}\right)
 =\prod_{j=1}^n\phi\!\left(\frac{ju/n+v}{a_n}\right)\\
 &\longrightarrow\Psi(u,v):=\exp\!\left(-\int_0^1|tu+v|\dd t\right).
\end{align*}
The integral defines a norm on $\R^2$, so $\Psi(u,v)\le e^{-c(|u|+|v|)}$
for some $c>0$. In particular $G_n/a_n\Rightarrow Z/2$.

\begin{lemma}\label{fourier}
For $b$ as in Proposition~\ref{local} and $V,T>0$,
\begin{equation}\label{tail}
 \lim_{A\to\infty}\limsup_{n\to\infty}\sup_{|v|\le V}
 \int_{A<|u|\le T a_n/b}|\Psi_n(u,v)|\dd u=0 .
\end{equation}
\end{lemma}
\begin{proof}
Choose $n_0$ so that for $m\ge n_0$ we have \eqref{half} and, by
\eqref{phi}, $m(1-|\phi(y/a_m)|)\ge c_1>0$ for $1/12\le|y|\le2$.
Fix $d>0$ with $1/d\ge\max_{n_0\le j\le2n_0}a_j$.

For $\max(2,4V)\le|u|\le d a_n$, halve $n$ with integer parts until
the first $m$ with $a_m\le a_n/|u|$. This occurs by entry into
$[n_0,2n_0]$. If $k$ halvings were used, \eqref{half} and the choice
of the first such $m$ give
\[
 \max(3^{-k},1/(3|u|))\le a_m/a_n\le1/|u|,\qquad
 n/m\ge2^k\ge |u|^{\log_3 2}.
\]
For $j\ge n/2$ and $|v|\le V$ we have $1/12\le|ju/n+v|a_m/a_n\le2$.
These factors give the integrable bound
\[
 |\Psi_n(u,v)|\le e^{-c_1n/(2m)}
 \le\exp(-c_1|u|^{\log_3 2}/2).
\]

For $d a_n\le|u|\le T a_n/b$ put $r=|u|/a_n$. The even function $F$
is uniformly continuous by its expectation formula. Also
\[
 \int_0^1F(rt)\dd t
 =\E\!\left[1-\frac{\sin(rD)}{rD}\right]
 \longrightarrow\Prob(D\ne0)>0\qquad(r\to\infty)
\]
by dominated convergence, with the ratio equal to one at zero.
This integral is continuous and positive for $r>0$ since $F$ is
positive near zero off the origin. Its infimum on $[d,\infty)$ is
therefore positive. With $\omega_F$ the modulus of continuity, mesh
comparison gives
\[
 \left|\frac1n\sum_{j=1}^n F\!\left(\frac{ju/n+v}{a_n}\right)
       -\int_0^1 F(rt)\dd t\right|
 \le\omega_F\!\left(\frac{T}{bn}+\frac V{a_n}\right)=o(1).
\]
Thus $|\phi|\le e^{-F/2}$ gives $|\Psi_n|\le e^{-c_2 n}$ for some
$c_2>0$ throughout this range, even for lattice laws. Its length is
$O(n^3)$ by Lemma~\ref{scale} and $1/b=o(n)$, proving \eqref{tail}.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{local}]
Set $Y=(G_n-a_nz)/b$. For Schwartz $f$ with compactly supported
$\widehat f(u)=\int e^{-\ii uy}f(y)\dd y$, inversion gives
\begin{equation}\label{inv}
 \frac{a_n}b\E[f(Y)e^{\ii vS_n/a_n}]
 =\frac1{2\pi}\int_{\R}\widehat f(bu/a_n)e^{-\ii uz}\Psi_n(u,v)\dd u .
\end{equation}
For fixed $v$ this is bounded uniformly in $z$ by Lemma~\ref{fourier}.
For $z\to0$, dominated convergence on bounded intervals and
\eqref{tail} give the limit $(\int f)L(v)$, where
\[
 L(v)=\frac1{2\pi}\int_{\R}\Psi(u,v)\dd u,\qquad
 L(0)=\frac1{2\pi}\int_{\R}e^{-|u|/2}\dd u=c_0 .
\]

Let $K$ be the squared modulus of the inverse Fourier transform of a
nonzero nonnegative smooth function of compact support, normalised
to integral one. Then $K$ is Schwartz, $K(0)>0$ and $\widehat K$ has
compact support. A rescaled multiple majorises $\ind_{[-R,R]}$.
Using it in \eqref{inv} at $v=0$ gives \eqref{conc}, with a constant
depending only on $R$ and the law.

For $f_J=w*(JK(J\,\cdot\,))$, also admissible in \eqref{inv},
\[
 \sum_{\ell\in\mathbb Z}\sup_{[\ell,\ell+1]}|w-f_J|\to0\qquad(J\to\infty).
\]
Indeed $f_J\to w$ uniformly, and on intervals at distance $h\ge1$
from the support of $w$ we have $|f_J|\le C\|w\|_1J^{-2}h^{-3}$.
By \eqref{conc}, $(a_n/b)\Prob(Y\in\,\cdot\,)$ assigns uniformly
bounded mass to every unit interval. The sum thus controls the
replacement error on the left of \eqref{inv} up to a constant.
Since $\int f_J=\int w$, taking $n\to\infty$ then $J\to\infty$
gives the limit $(\int w)L(v)$. The same bound handles uniform
perturbations on fixed compact support.

The exponential bound on $\Psi$ makes $L$ continuous and integrable.
For $w$ of integral one, normalise the measures in \eqref{mark}
by their masses, which tend to $c_0$. L\'evy's continuity theorem
gives a limit with transform $L/c_0$. Multiplying this law by $c_0$
gives $\nu$, with bounded continuous density
$(2\pi)^{-1}\int e^{-\ii vs}L(v)\dd v$ at $s$ by Fourier inversion.
Rescaling proves \eqref{mark} for every positive integral.
For zero integral the masses tend to zero.
\end{proof}

\section{Separation and conditional return estimates}

Assume $H_\infty=\infty$ and fix $x\in\R$. Let $0\le f\in C_c(E)$ have
support in $[\tau,1]\times[-R,R]$, where $0<\tau<1$ and $R>0$.
Extend $f$ by zero at time zero. With the notation of Lemma~\ref{clock},
put
\begin{align*}
 w(t,y)&=1-e^{-f(t,y)},& W_n&=w(t_n,H_N(G_n-x)),\\
 C(t)&=c_0\int_{\R}w(t,y)\dd y,& A&=\int_0^1 C(t)\dd t .
\end{align*}
Then $e^{-\Xi_N(f)}=\prod_{n\in I_N}(1-W_n)$. By Riemann summation
and Proposition~\ref{local}, respectively,
\begin{equation}\label{first}
 \sum_{n\in I_N}\lambda_n C(t_n)\to A,\qquad
 \E W_n=\lambda_n(C(t_n)+o(1)).
\end{equation}
Indeed, for $b=1/H_N$ and $z=x/a_n$, we have $b/a_n=\lambda_n$,
$1/b=o(n)$ and $z\to0$ uniformly on $I_N$. Every sequence of such
indices has a subsequence with $t_n$ convergent, hence $w(t_n,\cdot)$
uniformly convergent. This proves uniformity in \eqref{first}.

\subsection{Restricting the visits}
Fix $0<\eta<M$ and $0<\theta<1$. Choose $0<\delta<1$ so small that
$2\Prob(|\delta Z|>\eta/2)<1-\theta$. Set
$\ell_n=\lfloor\delta n\rfloor$, $r_n=n+\ell_n$ and
\begin{align*}
 B_n&=\{\eta a_n\le|S_n|\le M a_n\},\\
 D_n&=\{\max_{0\le j\le\ell_n}|S_{n+j}-S_n|\le\eta a_n/2\},
 \qquad p_n=\Prob(D_n).
\end{align*}
Use increments beyond $N$ if necessary. By symmetry,
\[
 1-p_n\le2\Prob(|S_{\ell_n}|>\eta a_n/2)
 \longrightarrow 2\Prob(|\delta Z|>\eta/2).
\]
Indeed, at the first strict crossing of the absolute threshold by
the fresh walk, the remaining sum has conditional probability at
least $1/2$ of being zero or having the sign of the crossing position.
The upper bound converges by Lemma~\ref{scale} and \eqref{domain}.
Thus $p_n\ge\theta$ eventually.

Write $\F_n=\sigma(X_1,\ldots,X_n)$, with $\F_0$ trivial. Define
\[
 V_n=W_n\ind_{B_n}\ind_{D_n}\frac{\theta}{\max(p_n,\theta)},\qquad
 \alpha=\frac{\theta}{c_0}\nu\{s:\eta\le|s|\le M\}.
\]
Then $0\le V_n\le W_n$ and $V_n$ is $\F_{r_n}$-measurable.
The deterministic factor compensates for the dependence of $p_n$
on $n$. Independence of $D_n$ from $\F_n$ and \eqref{mark} give,
uniformly on $I_N$ for large $N$,
\begin{equation}\label{ret}
 \E(V_n\mid\F_n)=\theta W_n\ind_{B_n},\qquad
 \E V_n=\lambda_n(\alpha C(t_n)+o(1)).
\end{equation}
Here the two intervals defining $B_n$ have $\nu$-null boundaries.

\begin{lemma}\label{exclude}
For large $N$, if $n\in I_N$ and $V_n>0$, then $W_m=0$ for
$n<m\le\min(r_n,N)$.
\end{lemma}
\begin{proof}
On $B_n\cap D_n$, each $S_{n+j}-x$, $1\le j\le\ell_n$, has the sign
of $S_n$ and magnitude at least $\eta a_n/4$, since eventually
$|x|\le\eta a_n/4$ uniformly on $I_N$. Thus for $T_i=i(G_i-x)$,
\[
 |T_{n+k}-T_n|=\left|\sum_{j=1}^k(S_{n+j}-x)\right|\ge k\eta a_n/4
 \qquad(1\le k\le\ell_n).
\]
If $V_nW_{n+k}>0$ and $n+k\le N$, the left side is at most
$(2+\delta)nR/H_N=o(a_n)$ by \eqref{scales}, a contradiction.
\end{proof}

\subsection{Two conditioning times}
An upper bound for visits uses the history at time $n$. To factor
products of retained weights we must wait until $r_n$.

\begin{lemma}\label{condition}
For large $N$, $m\in I_N$ and $0\le n<m/(1+\delta)$,
\begin{equation}\label{upper}
 \E(W_m\mid\F_n)\le C_{\delta,R}\lambda_m.
\end{equation}
For $n,m\in I_N$ with $m>K_N n$, on $\{V_n>0\}$ we have
\begin{equation}\label{factor}
 \E(V_m\mid\F_{r_n})=\lambda_m(\alpha C(t_m)+o(1))
\end{equation}
uniformly in the indices and the indicated histories.
\end{lemma}
\begin{proof}
For $0\le r<m$ let $d=m-r$ and use primes for the independent walk
formed from increments after $r$. Splitting the sums gives
\[
 S_m=S_r+S'_d,\qquad G_m=U+(d/m)G'_d,\qquad U=(rG_r+dS_r)/m .
\]
Thus $H_N(G_m-x)=(G'_d-a_dz)/b$ with
\[
 b=m/(dH_N),\qquad z=m(x-U)/(d a_d),\qquad 1/(bd)=H_N/m=o(1).
\]
For \eqref{upper} take $r=n$. Then $d/m\ge\delta/(1+\delta)$,
so $a_d/a_m$ is bounded away from zero by Lemma~\ref{scale} and
$b/a_d=O_\delta(\lambda_m)$. Apply \eqref{conc} to the fresh walk
at the arbitrary centre $a_dz$, using $W_m\le\ind_{\{|G'_d-a_dz|\le Rb\}}$.

For \eqref{factor} take $r=r_n<m$. On $\{V_n>0\}$, splitting $rG_r$
at $n$ and using $D_n$ yields
\[
 |S_r|\le(M+\eta/2)a_n,\qquad
 |G_r|\le |x|+R/H_N+(M+\eta/2)a_n .
\]
Since $m>K_N n$, we have $r/m\to0$, $d/m\to1$, $a_d/a_m\to1$ and
$a_n/a_m\to0$. Hence $S_r/a_m,U/a_m\to0$, $z\to0$ and
$b/a_d\sim\lambda_m$. The event $B_m$ becomes
\[
 \eta\le\left|S_r/a_m+(a_d/a_m)(S'_d/a_d)\right|\le M.
\]
The two intervals for $S'_d/a_d$ have endpoints tending to
$-M,-\eta,\eta,M$. Squeezing between fixed intervals with arbitrarily
close endpoints in \eqref{mark} and using atomlessness gives
\[
 \E(W_m\ind_{B_m}\mid\F_r)
 =\lambda_m\left(\nu\{s:\eta\le|s|\le M\}
       \int_{\R}w(t_m,y)\dd y+o(1)\right).
\]
If uniformity failed, we could choose indices and admissible states
with error after division by $\lambda_m$ bounded away from zero.
Passing to a subsequence with $t_m$ convergent would contradict
Proposition~\ref{local} for the fresh increments. By \eqref{ret}
and the tower property,
$\E(V_m\mid\F_r)=\theta\E(W_m\ind_{B_m}\mid\F_r)$, proving \eqref{factor}.
\end{proof}

\section{The Poisson limit}

Keep $\eta,M,\theta,\delta$ fixed. Set $F_{N,0}=1$ and, for $k\ge1$,
\[
 F_{N,k}=\sum_{\substack{n_1<\cdots<n_k\\n_i\in I_N}}
              \E\prod_{i=1}^k V_{n_i}.
\]

\begin{lemma}\label{tuples}
For each fixed $k\ge1$, $F_{N,k}\to(\alpha A)^k/k!$.
\end{lemma}
\begin{proof}
Call an increasing tuple separated if $n_{i+1}>K_N n_i$ for all $i<k$.
The sum of $\prod_i\lambda_{n_i}$ over tuples failing this condition
is at most $(k-1)e_N$. Indeed, choose a violating pair, sum its later
weight using \eqref{gap}, and bound each remaining sum by one.

A tuple with $n_{i+1}\le r_{n_i}$ contributes zero by Lemma~\ref{exclude}.
In all other tuples $n_{i+1}>(1+\delta)n_i$. Replace each $V_{n_i}$
by $W_{n_i}$ for an upper bound. Since $W_{n_i}$ is measurable at
$n_i$, successive conditioning at $n_{k-1},\ldots,n_1,0$ using
\eqref{upper} of Lemma~\ref{condition} yields
\[
 \E\prod_i V_{n_i}\le C_{\delta,R}^k\prod_i\lambda_{n_i}.
\]
Thus the total contribution of nonseparated tuples is bounded by
$C_{\delta,R}^k(k-1)e_N=o(1)$.

Uniformly over separated tuples,
\begin{equation}\label{product}
 \E\prod_{i=1}^k V_{n_i}
 =\left(\prod_{i=1}^k\lambda_{n_i}\right)
  \left(\prod_{i=1}^k\bigl(\alpha C(t_{n_i})\bigr)+o(1)\right).
\end{equation}
For $k=1$ use \eqref{ret}. For $k>1$ the product $P=\prod_{i<k}V_{n_i}$
is $\F_{r_{n_{k-1}}}$-measurable since $r_n$ increases. Wherever
$P>0$, \eqref{factor} applies to the last pair, giving
\[
 \left|\E(PV_{n_k})-\lambda_{n_k}\alpha C(t_{n_k})\E P\right|
 \le o(1)\lambda_{n_k}\E P .
\]
Induction and boundedness of $C$ prove \eqref{product}.

Since $\sum_{n\le N}\lambda_n=1$, the summed error is $o(1)$.
Restoring omitted tuples in the leading term costs at most
$(k-1)e_N\|\alpha C\|_\infty^k$. In the expansion of
$(\sum_{n\in I_N}\lambda_n\alpha C(t_n))^k$, terms with repeated
indices contribute at most
\[
 \binom{k}{2}\|\alpha C\|_\infty^k\sum_{n\le N}\lambda_n^2=o(1)
\]
by choosing an equal pair and using the vanishing mesh. Distinct
indices count each increasing tuple $k!$ times. Thus \eqref{first}
gives the claimed limit.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{poisson}]
Given the weights, let $L$ count successes in independent Bernoulli
trials with probabilities $V_n$, $n\in I_N$. Then
$\E\binom{L}{j}=F_{N,j}$ and $\Prob(L=0)=\E\prod_{n\in I_N}(1-V_n)$.
For $l>0$, $\sum_{j=0}^p(-1)^j\binom{l}{j}=(-1)^p\binom{l-1}{p}$,
whereas for $l=0$ the sum is one. Hence
\[
 \sum_{j=0}^{2q+1}(-1)^j F_{N,j}
 \le \E\prod_{n\in I_N}(1-V_n)
 \le \sum_{j=0}^{2q}(-1)^j F_{N,j}.
\]
Let $N\to\infty$ by Lemma~\ref{tuples}, then $q\to\infty$.
Both bounds tend to $e^{-\alpha A}$.

Since $0\le V_n\le W_n\le1$, telescoping gives
\[
 0\le\E\prod_{n\in I_N}(1-V_n)-\E e^{-\Xi_N(f)}
 \le\sum_{n\in I_N}\E(W_n-V_n)\longrightarrow(1-\alpha)A
\]
by \eqref{first} and \eqref{ret}. Consequently
\[
 e^{-\alpha A}-(1-\alpha)A
 \le\liminf_N\E e^{-\Xi_N(f)}
 \le\limsup_N\E e^{-\Xi_N(f)}\le e^{-\alpha A}.
\]
Now send $\eta\downarrow0$, $M\uparrow\infty$ and $\theta\uparrow1$,
choosing $\delta$ for each triple before taking the limit in $N$.
As $\nu(\R)=c_0$ and $\nu(\{0\})=0$, we have $\alpha\to1$. Thus
\[
 \lim_N\E e^{-\Xi_N(f)}
 =\exp\!\left(-c_0\int_E(1-e^{-f(t,y)})\dd t\dd y\right).
\]
This is the Poisson Laplace functional, by the Poisson generating
function for simple tests and monotone approximation. The Laplace
criterion \cite[Section~4]{BasrakPlaninic} gives vague convergence
in law. Indeed $(t,y)\mapsto(1/t,y)$ identifies $E$ with a closed
half-plane, where bounded sets are relatively compact.
\end{proof}

\section{Closest approaches and recurrence}

For $0<s<1$ and $b>0$, set $Q(s,b)=[s,1]\times[-b,b]$.
Its boundary has zero limiting intensity. By continuous upper and
lower approximation of the indicator, the count is vaguely continuous
at measures giving this boundary zero mass. Theorem~\ref{poisson}
and the count threshold $1/2$ therefore give, when $H_\infty=\infty$,
\begin{equation}\label{void}
 \Prob(\Xi_N(Q(s,b))=0)\to e^{-2c_0 b(1-s)} .
\end{equation}

\begin{proof}[Proof of Corollary~\ref{minimum}]
For standard Cauchy increments $\E e^{\ii uS_n}=e^{-n|u|}$, so take
$a_n=n$. Then $H_N=\log N+O(1)$ and for $m_N=\lceil N^\varepsilon\rceil$
we have $s_N=H_{m_N}/H_N\to\varepsilon$. For fixed $z>0$ put
$b_N=zH_N/\log N\to z$. Since $t_n$ is strictly increasing,
\[
 \left\{(\log N)\min_{m_N\le n\le N}|G_n-x|>z\right\}
 =\{\Xi_N(Q(s_N,b_N))=0\}.
\]
For every sufficiently small fixed $h>0$, eventually
\[
 Q(\varepsilon+h,z-h)\subset Q(s_N,b_N)
                  \subset Q(\varepsilon-h,z+h).
\]
Apply \eqref{void} to the two fixed rectangles and let $h\downarrow0$.
The survival probability tends to $e^{-4z(1-\varepsilon)/\pi}$.
Nonnegativity and $z\downarrow0$ give convergence at zero as well.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{rec}]
Suppose $H_\infty=\infty$. Fix a nonempty bounded open interval $J$ with
rational endpoints, its midpoint $x$ and an integer $m\ge1$.
For any fixed $R>0$, eventually $H_N/2>H_m$ and $R/H_N<|J|/2$.
A point in $Q(1/2,R)$ then gives a visit to $J$ after $m$.
By \eqref{void},
\[
 \Prob(G_n\in J\text{ for some }n>m)\ge1-e^{-c_0R}.
\]
Let $R\to\infty$ and intersect over $m$ and all such $J$.
Every nonempty open interval contains one of these intervals.

If $H_\infty<\infty$, \eqref{conc} with $b=1$ and $z=0$ gives
$\sum_n\Prob(|G_n|\le R)<\infty$ for each positive integer $R$.
Borel--Cantelli and countable intersection yield $|G_n|\to\infty$
almost surely.
\end{proof}

\paragraph{Example.}
Both alternatives occur. For $\beta\ge0$ consider the density
$g(y)=c_\beta |y|^{-2}(\log|y|)^\beta$ on $|y|\ge e$, zero elsewhere,
with normalising constant $c_\beta$. Put $L=\log(1/|u|)$. As $u\to0$,
\begin{align*}
 \frac{1-\phi(u)}{|u|L^\beta}
 &=2c_\beta\int_{e|u|}^\infty\frac{1-\cos v}{v^2}
       \left(1+\frac{\log v}L\right)^\beta\dd v\\
 &\longrightarrow 2c_\beta\int_0^\infty\frac{1-\cos v}{v^2}\dd v
 =:\kappa_\beta .
\end{align*}
Indeed for $L\ge1$ the power is bounded by one below $v=1$ and by
$(1+\log v)^\beta$ above it, giving dominated convergence.
For $a_1=1$ and $a_n=\kappa_\beta n(\log n)^\beta$ for $n\ge2$,
we obtain $n(1-\phi(u/a_n))\to|u|$, hence \eqref{domain}.
The integral test and Theorem~\ref{rec} give recurrence exactly for
$\beta\le1$.

\section*{Statements and Declarations}
\noindent\textbf{Data availability.} No datasets were generated or
analysed in this study.

\bibliographystyle{plain}
\bibliography{refs}
\end{document}